\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=30mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Reconstructing a graph from Kempe swaps with one spare colour},pdfauthor={Maxim Tverdov (submitting contributor)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{Reconstructing a graph from\\Kempe swaps with one spare colour}
\author{\normalsize Maxim Tverdov \enspace\textit{(submitting contributor)}\\
\small \href{https://orcid.org/0009-0007-7983-6175}{ORCID 0009-0007-7983-6175}}
\date{\small Version 2 \quad 1 January 2027}
\begin{document}
\maketitle

\begin{abstract}
A Kempe swap exchanges two colours on one connected component of the subgraph induced by those colours. We prove that the unlabelled graph of all proper colourings and their Kempe swaps determines both the original graph and the palette size among presentations with at least one spare colour. In particular, the map taking a graph of chromatic number $r$ to its Kempe graph on $r+1$ colours is injective up to isomorphism. A comparison of Laplacians identifies the palette size and constrains how an isomorphism acts on orbits of colour permutations. These constraints propagate between orbits, even when a single-vertex recolouring is mapped to a swap on several vertices. We then recover the original by comparing marked neighbourhoods in both directions. The graphs may be disconnected. If $\chi(G)<k$, a competing presentation of chromatic number $k$ exists exactly when $G$ contains a clique of order $k-1$. In that case every larger order occurs.
\end{abstract}


\section{Introduction}

Throughout, graphs are finite, simple, undirected and have at least one vertex. Write $[k]=\{1,\ldots,k\}$. A state of $G$ is a proper colouring $p:V(G)\to[k]$. Colours may be unused. For distinct $a,b\in[k]$, consider the subgraph induced by the vertices coloured $a$ or $b$. A Kempe move exchanges $a$ and $b$ on exactly one connected component of this subgraph, possibly an isolated vertex. The Kempe graph $\mathcal{K}_k(G)$ has all states as vertices and one edge for each such move. We forget the names of the states and all information attached to the edges.

Berthe et al. \cite[Theorem 1.5]{berthe} recover $G$ when $k\geq\chi(G)+2$. We consider Question 1.6 under the convention that both presentations have a spare colour. Section~7 treats the alternative in which the competing presentation need not have a spare.

\begin{theorem}[Reconstruction]\label{main}
Let $k>\chi(G)$ and $\ell>\chi(H)$. Then
\[
\mathcal{K}_k(G)\cong\mathcal{K}_{\ell}(H)\quad\Longrightarrow\quad k=\ell\quad\mathrm{and}\quad G\cong H.
\]
\end{theorem}

Taking $k=\chi(G)+1$ and $\ell=\chi(H)+1$ answers Question 1.6 affirmatively in the sense of injectivity on isomorphism classes. A spare colour means that some state omits a colour. It does not mean that every state does. The theorem is a uniqueness result and gives no polynomial running time.

\subsection{Why a comparison is needed}

The hypothesis on the competing presentation matters. For $k\geq 2$,
\[
\mathcal{K}_k(K_{k-1})\cong\mathcal{K}_k(K_k).
\]
Order the vertices of the smaller clique and append the missing colour to the list of their colours. On either side the states are permutations and a move exchanges two symbols. The larger clique has no spare. This is the simplest instance of the transposition graphs discussed in \cite[Section 3]{berthe}.

Even within a single presentation, the distinction between a recolouring and a larger swap can disappear. Take the path $u,v,w$ with three colours. At every state change the colour of $u$ to the unique colour different from both its current colour and that of $v$. This defines an involution of the states. For a pair containing the colour of $v$, the only move on that pair is its global exchange, which commutes with the involution. For the remaining pair the moves flip the two leaves individually, and these flips commute as well. Thus the involution is an automorphism. It sends the edge
\[
(2,1,2)\ \longleftrightarrow\ (2,3,2)\quad\mathrm{to}\quad(3,1,2)\ \longleftrightarrow\ (1,3,2).
\]
The first move changes only the centre. The second changes two vertices. Both endpoints on the left omit a colour, whereas both on the right use all three. The unordered pair of exchanged colours survives.

\subsection{Related work and strategy}

For moves changing a single vertex, Hogan et al. \cite{hogan} used local neighbourhoods and squares to recover the original for large palettes. Berthe et al. \cite{berthe} and Asgarli, Krehbiel and Levinson \cite{akl} obtained reconstruction at one spare colour. The latter authors also exclude competing presentations with no spare under that move rule. Their use of hypercubes to make local labels consistent is particularly relevant here. Hearn \cite{hearn} considers partitions into independent sets under single-vertex moves. Our states retain distinct colourings even when they define the same partition.

For Kempe swaps, the proof in \cite[Section 3]{berthe} detects single-vertex moves under a stronger palette assumption. We instead study a hypothetical state isomorphism. Spectral equality first separates the factors arising from connected components of the original. On each matched factor we transport constraints on colour permutations along every move. Either one permutation carries all exchanged pairs, or both state factors are single orbits. In the first case we mark the moves involving one chosen colour. At maximum order our local construction gives a spanning supergraph of the original. A comparison in the reverse direction removes the possible extra edges.

\section{The spectral comparison}

For this section assume only $k\geq 2$ and that $G$ admits a proper $k$-colouring. Fix a connected component $A$ of $\mathcal{K}_k(G)$. Use the counting inner product on real functions on $A$. Write $L$ for the combinatorial Laplacian, so
\[
(Lf)(p)=\sum_{q\sim p}(f(p)-f(q)).
\]
An edge has a unique unordered pair of colours, read at any changed vertex in a given presentation. For each vertex $v$ and colour $c$, put $f_{v,c}(p)=[p(v)=c]$, where brackets denote indicators. Exactly one move sends $v$ to any prescribed different colour. Its support is the component through $v$ for that pair. Consequently
\begin{equation}\label{ind}
Lf_{v,c}=k f_{v,c}-1.
\end{equation}

Let $U$ be a connected component of $G$, or all of $G$. The symmetric group $S_k$ acts by $(gp)(v)=g(p(v))$ on $U$, leaving the other sites fixed. Each transposition is realised by swapping its two-colour components in $U$ one at a time. Their vertex sets do not change during these swaps. The action therefore preserves $A$, and it preserves adjacency since no edge of $G$ leaves $U$. In particular, each vertex of $U$ has each colour equally often on $A$.

Write $P$ for the average over this action, $T_{ab}f(p)=f((a\,b)p)$ and $L_U$ for the Laplacian using only moves in $U$. Here $I$ denotes the identity operator. The projection $P$ is orthogonal and commutes with $L$. Set $B=\sum_{a<b}(I-T_{ab})$.

\begin{lemma}[Comparison]\label{chain}
In the order of quadratic forms,
\begin{equation}\label{psd}
L\succeq L_U\succeq B\succeq k(I-P).
\end{equation}
The kernel of the first difference consists of functions constant along moves outside $U$. The second kernel consists of functions affine in the sign coordinates of every two-colour cube in $U$. A function $h$ belongs to the third kernel precisely when on each orbit it has a representation
\begin{equation}\label{linear}
h(gp)=\sum_{s=1}^{k}u_s(g(s))\qquad(g\in S_k),
\end{equation}
where the real functions $u_s$ on $[k]$ may depend on the base state $p$.
\end{lemma}

\begin{proof}
The quadratic form of $L-L_U$ is the sum of squared differences over the omitted edges. Fix a pair $a,b$. Its moves in $U$ partition $A$ into cubes. A cube has one sign coordinate for each connected component on that pair, with the two signs recording its two orientations. A move flips one sign and $T_{ab}$ flips all signs. On a product of $j$ distinct sign coordinates, the cube Laplacian has eigenvalue $2j$ and $I-T_{ab}$ has eigenvalue $1-(-1)^j$.

These sign products form an orthogonal basis. The difference of the eigenvalues is nonnegative and vanishes exactly in degrees zero and one, also giving the asserted description for a cube of dimension zero. This is the usual antipodal cube comparison, as in \cite[Section 2]{kn}. Summing over the pairs retains the intersection of their kernels because each difference is positive semidefinite.

For the last inequality, restrict to the orbit of $p$ and pull a function back to $S_k$ by $g\mapsto gp$. Each orbit point has exactly $|\mathrm{Stab}(p)|$ preimages. Thus both the energy and the squared distance to constants are multiplied by that same number. The pullback of $B$ acts by summing differences over left transpositions. The right-transposition sum agrees, since conjugation permutes the transpositions.

Here are details of the gap and its equality space, familiar from the transposition graph \cite{eff}. Each centred cell $[g(s)=j]-1/k$ is an eigenfunction of eigenvalue $k$ by direct counting. Constants and cells span the functions in \eqref{linear}. For $k=2$ they span everything. Inductively, let $F$ be orthogonal to their span on $S_k$. For each fixed $s$ the sum of $F$ over each slice $g(s)=j$ vanishes. On each such slice the right transpositions avoiding $s$ give the transposition graph of $S_{k-1}$. Its gap is $k-1$ by induction. Sum the bounds over the labels $j$ and then over $s$. Each transposition occurs $k-2$ times. With $B_*$ denoting the full transposition Laplacian this gives
\[
(k-2)\langle F,B_* F\rangle\geq k(k-1)\|F\|^2.
\]
For $k\geq3$ the resulting lower bound on this orthogonal complement is strictly larger than $k$. This proves the gap and the kernel description, including orbits with nontrivial stabilisers.
\end{proof}

\begin{proposition}[Palette size]\label{palette}
On any state component, the least threshold $t$ for which all eigenfunctions of $L$ of eigenvalue at most $t$ jointly separate the states is $k$.
\end{proposition}

\begin{proof}
Take $U=G$. If $Lz=\lambda z$ with $\lambda<k$, then $(I-P)z$ is either zero or an eigenfunction of the same eigenvalue. Inequality \eqref{psd} forces it to be zero. Thus these functions are constant on every palette orbit. Each orbit has several states since $G$ is nonempty and $k\geq2$. At level $k$ the centred indicators from \eqref{ind} already separate every pair of states.
\end{proof}

This is a separating threshold. The proof allows positive eigenvalues below it on the palette-invariant subspace. An isomorphism of state components preserves the threshold, hence determines a common palette size without any spare-colour assumption.

\section{Transport between permutation orbits}

Suppose $k\geq3$ and let $\Phi:A\to D$ be an isomorphism between state components for $G$ and $H$ with this same palette. Write the connected components of $G$ as $G_i$ and those of $H$ as $H_j$. Every move acts in exactly one original component. It follows, by projecting paths and lifting individual moves, that $A$ is a Cartesian product of state components $A_i$ for the $G_i$. The analogous product for $D$ has factors $D_j$. In a Cartesian product an edge changes just one factor along an edge of that factor.

Fix $i$ and use $U=G_i$ in Lemma \ref{chain}. In this section $g$ acts on $G_i$ only. For a target vertex $v$ and colour $c$ put
\[
f(p)=[\Phi(p)(v)=c],\qquad m=Pf,\qquad h=f-m.
\]
Equation \eqref{ind} pulls back to $Lf=kf-1$. Hence $Lh=kh$ and $Ph=0$. In particular,
\[
0=\langle h,(L-L_U)h\rangle+\langle h,(L_U-B)h\rangle+\langle h,(B-k(I-P))h\rangle.
\]
Each summand is nonnegative. A positive semidefinite symmetric operator has zero quadratic form at a vector only if it kills that vector. Thus all three kernel descriptions in Lemma \ref{chain} hold for the same $h$. This argument requires no commutation between the three differences.

\begin{lemma}[Transport]\label{transport}
For a move $pq$ in $G_i$ with pair $\tau=(a\,b)$, there are real numbers $t_1,\ldots,t_k$ such that
\begin{equation}\label{bridge}
f(gp)-f(gq)=m(p)-m(q)+t_{g(a)}-t_{g(b)}
\end{equation}
for every $g\in S_k$. Moreover, $m(p)-m(q)$ is integral on every edge of $A$.
\end{lemma}

\begin{proof}
Set $D_0(g)=h(gp)-h(gq)$. On the cube containing the edge from $gp$ to $gq$ the antipode acts by $g\tau g^{-1}$. It takes the ordered edge to the edge from $g\tau p$ to $g\tau q$. The sum of an affine function at opposite points is constant. Hence $D_0(g\tau)=-D_0(g)$.

Subtract the two expansions \eqref{linear} to write $D_0(g)=\sum_s e_s(g(s))$. Right multiplication by $\tau$ interchanges the arguments at positions $a,b$. All other terms cancel in the difference
\[
2D_0(g)=D_0(g)-D_0(g\tau)=(e_a-e_b)(g(a))-(e_a-e_b)(g(b)).
\]
This gives $D_0(g)=t_{g(a)}-t_{g(b)}$ with $t_j=(e_a(j)-e_b(j))/2$. Adding back the orbit means gives \eqref{bridge}.

For distinct $x,y,z$, use the ordered images $(x,y),(y,z),(x,z)$ of $(a,b)$ in \eqref{bridge}. Add the first two values and subtract the third. The $t$ terms cancel, leaving $m(p)-m(q)$, an integer since $f$ is Boolean. On edges outside $G_i$, the difference of $m$ is the difference of $f$ by the first kernel condition.
\end{proof}

\begin{lemma}[Dichotomy]\label{dichotomy}
Either $f$ is invariant under the action on $G_i$, or $m$ is identically $1/k$ and $f$ depends only on the coordinate in $A_i$. Call the second case balanced relative to $i$.
\end{lemma}

\begin{proof}
Connectedness and integrality give a single residue of $m$ modulo one. Since $0\leq m\leq1$, either $m$ takes only the values zero and one or it is constant strictly between them. In the first case every orbit average forces $f=m$ there. In the second, averaging over $A$ gives $1/k$ by the target colour frequencies. With the coordinate in $A_i$ fixed, moves outside $G_i$ connect all choices of the other coordinates. Both $h$ and $m$ are constant along these moves.
\end{proof}

\begin{proposition}[Matching factors]\label{matching}
The original graphs have equally many connected components. After matching these components, $\Phi$ is the product of isomorphisms $A_i\to D_{j(i)}$.
\end{proposition}

\begin{proof}
If one indicator at $v$ is balanced relative to $i$, all are. Otherwise a different colour, which occurs somewhere on $D$, occupies an entire source orbit, contradicting balance there. The same balance propagates to every neighbour of $v$. An invariant neighbour would have a constant colour on an orbit where $v$ takes every colour, contradicting properness. Thus balance extends throughout a target component.

For each $i$ some target component must be balanced relative to $i$, since some permutation on $G_i$ moves a state and $\Phi$ is injective. No target component can be balanced relative to two distinct source components. A function depending separately on either of two independent product coordinates is constant, whereas each target indicator is nonconstant. This gives at least as many target components as source components. The inverse gives equality. Each matched target coordinate now depends only on its matched source coordinate. The resulting maps are bijections by bijectivity of $\Phi$, and preserving adjacency in both directions on product fibres makes them graph isomorphisms.
\end{proof}

The matching is attached to the chosen state component. We will apply this proposition twice, and the two matchings may differ. We have not used uniqueness of Cartesian prime factorisation. In fact the proposition gives a primality statement directly.

\begin{corollary}[Cartesian primality]\label{prime}
If $G$ is connected, $k\geq3$ and $\mathcal{K}_k(G)$ is nonempty, every connected component of $\mathcal{K}_k(G)$ is prime for the Cartesian product.
\end{corollary}

\begin{proof}
If such a component were $X\square Y$ with both factors nontrivial, take two disjoint copies of $G$. On the product of the two copies of this state component, exchange the two $X$ coordinates while keeping both $Y$ coordinates fixed. This is an automorphism. Each output copy depends on both input copies, contrary to Proposition \ref{matching}.
\end{proof}

\section{How colour pairs are transported}

Fix one matched pair of connected originals $U,V$, with state components $C,E$ and factor isomorphism $\phi:C\to E$. Write $g$ for a palette permutation on $U$. Fixing the other source factors in Proposition \ref{matching} shows that every indicator $f(p)=[\phi(p)(v)=c]$ on $C$ is balanced. In particular, $g\mapsto f(gp)$ has mean $1/k$ and is of the form \eqref{linear}, since adding a constant preserves that form.

\begin{lemma}[A single cell]\label{cell}
A Boolean function on $S_k$ of the form \eqref{linear} and mean $1/k$ is $[g(s)=j]$ for one pair of indices $s,j$.
\end{lemma}

This is a degree-one case of \cite[Theorem 28 and Corollary 2]{efp}. See also \cite{eff} and the clarification in \cite[Section 2]{filmus}. We give the short argument to specify exactly what is used.

\begin{proof}
Write the function as $\sum_s M_{s,g(s)}$. Comparing assignments differing on two rows shows that every alternating sum around a two-by-two submatrix is integral. Replace $M_{ij}$ by $M_{ij}-M_{i1}-M_{1j}+M_{11}$. The entries are now integers. The removed sum is independent of $g$ and integral, so restore it by adding it to every entry of one row.

There is a zero assignment because the mean is less than one. Permute columns to put that assignment on the diagonal. Subtract each diagonal entry from its row, preserving all assignment sums. Every directed cycle has nonnegative weight, since it extends to a permutation by fixed points. With $d_i$ the shortest path distance from a fixed index to $i$ for these integer arc weights, the entries $M_{ij}+d_i-d_j$ are nonnegative integers and give the same assignment sums. The mean equals their total divided by $k$. Thus precisely one entry is one and all others vanish. Undoing the column permutation gives the claim.
\end{proof}

\subsection{Cells along an edge}

At each $p\in C$ and each vertex $v$ of $V$ the $k$ events for the possible output colours partition $S_k$ into cells. Two disjoint cells share a row index $s$ or a column index $j$, since distinct positions can have any two distinct images. If two share a row and have different column indices, each other cell must lie in that row. The column argument is identical. This partition observation also occurs in \cite[Lemma 3.2]{dz}. Thus the output at $v$ takes one of two forms, for a permutation $\pi_{v,p}$,
\begin{equation}\label{types}
\phi(gp)(v)=\pi_{v,p}(g(s_{v,p}))\quad\mathrm{or}\quad\phi(gp)(v)=\pi_{v,p}(g^{-1}(j_{v,p})).
\end{equation}
We call these the row and column forms, respectively.

Let $pq$ have colour pair $\tau=(a\,b)$. The means at $p,q$ agree. Adding \eqref{bridge} at $g$ and $g\tau$ gives
\begin{equation}\label{carry}
f(gp)+f(g\tau p)=f(gq)+f(g\tau q).
\end{equation}
For a cell $(s,j)$ at $p$ the left side is the multiplicity of $g^{-1}(j)$ in the multiset $\{s,\tau s\}$. Suppose the cell at $q$ is $(s',j')$. If $j\ne j'$, the two preimages range over all ordered distinct positions. Two functions agreeing at every pair of distinct arguments must both be constant when $k\geq3$, since any two arguments have a common third choice. The multiplicity function is nonconstant. Hence $j'=j$ and the two multisets are equal.

For the ordered list of output colours the column indices are therefore unchanged along every edge. They are all distinct in a row and all equal in a column, so each vertex has a fixed type on $C$. In row form $\pi_v$ is fixed and $s_v(q)$ equals $s_v(p)$ or $\tau s_v(p)$. In column form $j_v$ is fixed and $\pi_{v,q}$ equals $\pi_{v,p}$ or $\pi_{v,p}\tau$, since the inverse permutation can only exchange the two affected positions.

The input action and output relabellings play different roles here. In a row the relabelling stays fixed while the input position may move. In a column the input label stays fixed while the relabelling may change.

A row and a column cannot be adjacent in $V$. At a fixed state one can prescribe $g(s)\ne j$ and $g^{-1}(j)\ne s$ independently, since the two prescriptions specify distinct positions and distinct images. In detail, for $x\ne j$ and $y\ne s$ the assignments $g(s)=x$ and $g(y)=j$ extend to a permutation. The two sets of relabelled outputs have size $k-1$ and intersect. Choosing equal outputs contradicts properness. By connectedness all vertices have the same type.

\subsection{The two possibilities}

\begin{proposition}[Pairs or one orbit]\label{pairs}
An orbit is free if only the identity fixes any of its states. In row form one permutation $\pi$ sends the pair of every edge of $C$ to the pair of its image. In column form both $C$ and $E$ consist of one free palette orbit.
\end{proposition}

\begin{proof}
In row form consider adjacent $u,v$ in $V$. If their positions differ at any state, their inputs range over all ordered distinct labels. Properness forces $\pi_u=\pi_v$, since otherwise some distinct inputs give equal outputs. If their positions always agree, their outputs are related by the fixed permutation $\pi_v\pi_u^{-1}$ everywhere in $E$. Swapping the colour of $u$ with a third colour on the component through $u$ changes its output while keeping $v$ fixed, a contradiction. Connectivity gives one permutation, also for a singleton. On an edge at least one output changes. By the transport rule any changed position exchanges $a,b$ before relabelling, proving the pair assertion.

In column form any permutation $h$ fixing $p$ satisfies $h^{-1}g^{-1}(j_v)=g^{-1}(j_v)$ for every $g$, by applying \eqref{types} at $g$ and $gh$. As $g$ varies, every position occurs, so $h$ is the identity.

For a neighbour $y$ of $\phi(gp)$ write $q=g^{-1}\phi^{-1}(y)$. Then $pq$ is an edge, since $\phi$ and the source action of $g$ preserve adjacency in both directions. Write $\tau$ for the pair of $pq$. At a vertex with fixed label $j$ write $a=g^{-1}(j)$ and let $\pi$ be its relabelling at $p$. A change from $\pi(a)$ to $\pi(b)$ forces $\tau=(a\,b)$ and the new relabelling $\pi\tau$. Once $\tau$ moves $a$, an unchanged output at another vertex with the same label forces its relabelling to stay fixed.

Suppose adjacent vertices have the same label $j$. At $p$ let their relabellings be $\pi,\rho$ and put $r=\rho^{-1}\pi$. Varying $g$ shows that $r$ has no fixed points. We pull back two moves from the same state.

\textbf{First move.} For arbitrary $a$ choose $g$ with $g^{-1}(j)=a$. At $\phi(gp)$ swap $\pi(a),\rho(a)$ on the component containing the edge. Both endpoints change. For the pulled-back pair $\tau_1$ the same $b=\tau_1(a)$ must satisfy
\[
\pi(b)=\rho(a),\qquad \rho(b)=\pi(a).
\]
Hence $r(a)=b$ and $r(b)=a$. Although the pulled-back edge depends on $g$, the permutation $r$ at $p$ does not. Since $a$ and $p$ were arbitrary, the relative permutation is an involution at every state.

\textbf{Second move.} Start again at $\phi(gp)$. Choose $c$ outside $\{a,r(a)\}$. Since $\pi(r(a))=\rho(a)$, swapping $\pi(a),\pi(c)$ on the first endpoint's component leaves the second endpoint fixed. At the pulled-back neighbour the relabellings must be $\pi\tau_2,\rho$ for $\tau_2=(a\,c)$. Thus $r\tau_2$ is an involution too. This forces $r$ to commute with $\tau_2$ and hence to preserve $\{a,c\}$, contrary to $r(a)\notin\{a,c\}$.

Adjacent vertices now have different fixed labels. Their preimages can be any distinct positions, so properness forces the two relabellings to agree at each state. By connectivity there is a common $\pi_p$. With $j$ the word of fixed labels,
\[
\phi(gp)=\pi_p g^{-1}j.
\]
For fixed $p$ this fills the orbit of $j$. Every state of $E$ lies in that orbit by taking $g$ to be the identity at its preimage. Injectivity gives $C=S_k p$. Its action is free, so both orbits have size $k!$.
\end{proof}

The column alternative is genuine. Inversion on the permutation states of the clique example is an automorphism since conjugates of transpositions are transpositions. Its effect on the pair can depend on the current state. See Ganesan \cite{ganesan} for the automorphism group of this graph.

\section{Reconstruction with a marked colour}

Let $W$ be a graph and fix a colour $d$. In one state component mark each edge whose exchanged pair contains $d$. Retain all edges, including unmarked ones. At a root $p$, form the subgraph induced by the neighbours reached by marked edges, using ordinary adjacency. Call its connected components classes. Construct $F(p,d)$ on these classes. Join two different classes if some representatives $x,y$ have no common neighbour other than $p$ reachable from both by marked edges. Both the classes and this test use only the rooted graph and the binary mark.

For clarity, the edge joining two marked neighbours in the first step may itself be unmarked. Indeed, recolouring a single $d$ vertex to two different available colours gives two neighbours joined by a swap that avoids $d$. In the common-neighbour test both edges of the completion must be marked.

\begin{lemma}[Marked neighbourhood]\label{decode}
There are at most $|V(W)|$ classes. At equality $F(p,d)$ contains a spanning copy of $W$. If $d$ is unused at $p$, equality holds and $F(p,d)\cong W$.
\end{lemma}

\begin{proof}
Consider two marked moves from $p$. For the same pair their supports are different components of the same two-colour graph. The resulting neighbours cannot be adjacent, since their difference would require swapping both components. For different pairs $\{d,a\}$ and $\{d,b\}$, disjoint supports display three colours among the changed positions. An intersection consists of vertices originally coloured $d$. At such a vertex the outputs have colours $a,b$. Any position in just one support also displays $d$, ruling out adjacency. Identical supports must consist of a single $d$ vertex since the support is connected and the $d$ vertices are independent. Conversely two different recolourings of that vertex are adjacent, as both new colours are absent from its neighbourhood.

It follows that the classes are cliques. Each move meeting a non-$d$ vertex gives its own class. The non-$d$ portions of these supports partition the non-$d$ vertices, since each such vertex belongs to one component on its colour and $d$. The other classes correspond to $d$ vertices admitting at least one singleton recolouring. This proves the bound. At equality each non-$d$ vertex $u$ indexes one move supported on $u$ and all its $d$ neighbours, and each $d$ vertex indexes a nonempty class of singleton recolourings.

Consider adjacent vertices $u,v$ of colours $a,b$ different from $d$. Let $x,y$ be the results of their indexed moves. At $u$ the two values are $d,a$. A common marked successor must take one of these two values there, since a marked move from $a$ either keeps $a$ or changes it to $d$. Returning to $a$ from $x$ forces the inverse move through $u$ and hence the root $p$. Any other completion must take $d$ at $u$ and, symmetrically, at $v$. This violates properness.

If $u$ has colour $d$ and $v$ has colour $b$, choose a singleton recolouring of $u$ to some $a$, necessarily different from $b$. Compare it with the move indexed by $v$, which sends $u$ to $b$. A common marked successor must have colour $d$ at $u$. From the singleton recolouring this forces its inverse. Thus each original edge gives an edge of $F(p,d)$.

When $d$ is unused, every vertex gives one singleton move to $d$. For two nonadjacent vertices these moves can be made in either order, yielding a common marked successor other than $p$. No extra edge occurs.
\end{proof}

In particular, in a marked state graph containing a root that omits $d$, maximise the number of classes and then minimise the number of edges of $F(p,d)$. This recovers $W$ without having to recognise which roots omit $d$.

\section{Comparing the two presentations}

\begin{proof}[Proof of Theorem \ref{main}]
By Proposition \ref{palette}, the palette sizes coincide. If $k=2$, both originals are edgeless and the number of states is two to the power of their order. Assume $k\geq3$.

\textbf{First choice of root.} Since $k>\chi(G)$, choose a colouring of $G$ omitting a colour $d$. Restrict the isomorphism to the state component containing it. Use Proposition \ref{matching} to match the connected components of the originals. For one matched pair $U,V$ write $p$ for the restriction of the chosen state to $U$ and $q=\phi(p)$ for its image in the matched state factor. Put $n(W)=|V(W)|$ and $e(W)=|E(W)|$.

In the row case of Proposition \ref{pairs}, the marks for $d$ on the source correspond exactly to the marks for $\pi(d)$ on the target. The two class counts agree, and the two graphs constructed from the classes are isomorphic. By Lemma \ref{decode},
\[
n(U)\leq n(V).
\]
If equality holds, $U$ contains a spanning copy of $V$. This conclusion holds even if $q$ uses every colour.

In the column case $p$ cannot omit two colours, since the transposition of two omitted colours would fix it. Its state component is a single orbit. If a colour repeats, changing one occurrence to $d$ is a legal singleton move which changes the partition into colour classes. This contradicts the orbit description. Thus $p$ uses $k-1$ colours once each. If two vertices were nonadjacent, one could take the other's unique colour by a singleton move, again changing the partition. Hence $U=K_{k-1}$ up to isomorphism. The target orbit has size $k!$, so at least $k-1$ colours occur and $n(V)\geq n(U)$. At equality all its colours in use are distinct, and the same nonedge argument gives $V\cong K_{k-1}$.

\textbf{Second choice of root.} Summing gives $n(G)\leq n(H)$. Since $k>\chi(H)$, apply the same argument to the inverse starting at a colouring of $H$ omitting a colour. This gives the reverse inequality. The matchings may differ, but in each matching the nonnegative differences in orders sum to zero. All matched orders therefore agree.

Thus every pair in the first matching gives $e(U)\geq e(V)$ by spanning inclusion. Summing in each direction gives $e(G)=e(H)$. Again the nonnegative differences vanish term by term in the first matching. Every spanning inclusion is an isomorphism. Taking disjoint unions gives $G\cong H$.
\end{proof}

\section{Competing presentations without a spare colour}

What changes if only the first graph has a spare colour? A presentation with at most one colour has at most one state, whereas $G$ has at least two states by permuting colours in any proper colouring. Thus Proposition~\ref{palette} applies to both presentations and identifies the palette size. We may therefore use the same $k$ on both sides. For $k\geq3$, the first matching in Section~6 already gives $n(G)\leq n(H)$ for any $k$-colourable competitor $H$. At equality all matched orders agree, so $H$ embeds as a spanning subgraph of $G$ and $\chi(H)\leq\chi(G)<k$.

Write $c_k(H)$ for the number of connected components of $H$ with chromatic number $k$.

\begin{theorem}[Clique criterion]\label{clique}
Let $k\geq 2$ and $\chi(G)<k$. There exists a graph $H$ with
\[
\chi(H)=k \qquad\text{and}\qquad
\mathcal K_k(H)\cong\mathcal K_k(G)
\]
if and only if $G$ contains a clique of order $k-1$. When such graphs exist, their possible orders are precisely the integers greater than $n(G)$. Every such $H$ satisfies
\[
n(H)-n(G)\geq c_k(H)\geq 1.
\]
\end{theorem}

\begin{proof}
\emph{Construction.}
Let $S$ be a clique of order $k-1$ in $G$. Add any positive number of pairwise nonadjacent vertices, each with neighbourhood exactly $S$, to obtain $H$. Every proper $k$-colouring of $G$ has a unique extension: each new vertex must receive the unique colour $m$ missing on $S$. Since $S$ together with one new vertex forms a $k$-clique, $\chi(H)=k$.

Fix a colouring and its extension. For a colour pair avoiding $m$, the induced subgraph is unchanged. For $\{m,a\}$, each new vertex is a leaf in the two-colour subgraph, attached to the unique vertex of $S$ coloured $a$. Thus no old components merge and no new component appears. Restriction bijects the two sets of components for each pair and carries a swap on an extended component to the swap on the original one. By uniqueness of extension this correspondence also works in reverse. This proves the isomorphism for every prescribed larger order.

\emph{Necessity and the order bound.}
Suppose $\chi(H)=k$ and $\mathcal K_k(H)\cong\mathcal K_k(G)$. For $k=2$, $G$ is edgeless and contains a one-vertex clique. A bipartite graph with $t$ components has $2^t$ proper two-colourings, since each component admits exactly two choices. Thus $H$ has $n(G)$ components. Each contributes its order minus one to $n(H)-n(G)$, and each component of chromatic number two contributes at least one.

Now let $k\geq3$. Choose a colouring of $G$ omitting $d$ and restrict the isomorphism to its state component. Apply Proposition~\ref{matching} and the first choice of root in Section~6. For each matched pair of connected components $U$ of $G$ and $V$ of $H$ we have $n(U)\leq n(V)$, with equality only if $U$ contains a spanning copy of $V$. These conclusions use no spare colour on the target side. If $\chi(V)=k$, equality would imply $k\leq\chi(U)<k$. Summing over the matching gives the asserted bound, since at least one component of $H$ has chromatic number $k$.

Fix such a component $V$ and its partner $U$. Write $p$ for the local root on $U$ and $q$ for its image on $V$. In the column case of Proposition~\ref{pairs}, Section~6 already gives $U\cong K_{k-1}$. In the row case, let $e=\pi(d)$ for the permutation on this factor. Mark moves involving $d$ on the source and $e$ on the target. The factor isomorphism preserves these marks in both directions.

Since $q$ uses every colour, choose $x$ with $q(x)=e$. For each $a\ne e$, swap the $\{e,a\}$-component through $x$ to obtain $q_a$. These marked neighbours are distinct because $q_a(x)=a$. For distinct $a,b\ne e$, their only common neighbour along marked edges is $q$. Indeed, any such neighbour $z$ satisfies
\[
z(x)\in\{a,e\}\cap\{b,e\}=\{e\}.
\]
The only marked move from $q_a$ returning $x$ to $e$ undoes the original swap, since the two-colour component through $x$ is unchanged by that swap.

At $p$, each marked move recolours a single vertex to $d$, because $d$ is absent. The preimages of the $q_a$ therefore specify distinct vertices $u_a$ of $U$. If $u_a$ and $u_b$ were nonadjacent, we could recolour both to $d$ in either order by marked singleton moves. This would give a second common marked neighbour, contrary to the preceding paragraph. Thus the $u_a$ form a clique of order $k-1$ in $U$.
\end{proof}

For example, $C_5$ has chromatic number three but no triangle. Its four-colour Kempe graph admits no presentation of chromatic number four. In contrast, every bipartite graph with an edge admits a competing three-chromatic presentation at $k=3$.

Theorem~\ref{clique} determines which graphs admit a competitor and which orders occur. It does not classify the individual competitors up to isomorphism.

The proof leaves open how to turn the comparison into an efficient reconstruction algorithm at one spare colour. Proposition \ref{palette} uses the unlabelled graph alone. Lemma \ref{decode} needs a mark. The proof compares such marks through an isomorphism of two given presentations, without providing a general procedure for selecting them from the unlabelled graph.

\section*{Formal verification and revision history}

Theorem~\ref{main} appeared in \href{https://hexagonmath.org/2612.11655v1}{Hexagon 2612.11655v1}. This revision adds Theorem~\ref{clique} and its proof. Both theorem statements have been proved in Lean~4.37.1. The \href{https://github.com/Spacetime-Research-Lab/kempe-reconstruction/tree/04edbdc8c5f8fa4429d4b9acedecb893ddc4c859}{proof repository (commit \texttt{04edbdc})} includes the pinned dependencies and reproduction instructions. The targets in \texttt{Challenge.lean} are named \texttt{KempePalomar.reconstruction} and \texttt{KempePalomar.cliqueCriterion}, respectively. The file containing the corresponding proofs is \texttt{Solution.lean}. The command \verb|sh scripts/check.sh --replay| checks the proof modules and replays them through the Lean kernel. The \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/52863612472}{Palomar mechanical verification run} for this commit succeeded on 30 December 2026. This check does not establish priority or constitute peer review. The correspondence between the formal statements and the prose remains a matter for human inspection.

\section*{Declaration of generative AI use}

Maxim Tverdov initiated and coordinated this investigation. OpenAI ChatGPT (Astra, Pro) developed the mathematical arguments, searched the literature, wrote code for finite checks, assisted with the Lean formalization and drafted the manuscript. Anthropic Claude Fable was used to seek counterexamples, attempt a separate solution and review the arguments. Neither finite checks nor model assessments are premises of the proofs. The contributor has checked and understood parts of the work. The manuscript has not undergone independent human mathematical review.

\end{document}